\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,left=1.10in,right=1.10in,top=1.03in,bottom=.93in,
 headheight=22pt,headsep=.22in,footskip=.40in]{geometry}
\usepackage{graphicx,xcolor,flafter,placeins,caption,fancyhdr,titlesec,needspace,accsupp}
\definecolor{ink}{HTML}{193441}
\definecolor{linktone}{HTML}{155B83}
\definecolor{grayink}{HTML}{475965}
\definecolor{hairline}{HTML}{BECBD0}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\graphicspath{{figures/}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\thesection}{.58em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\thesubsection}{.58em}{}
\titlespacing*{\section}{0pt}{2.1ex plus 1.1ex minus .2ex}{.85ex plus .2ex}
\titlespacing*{\subsection}{0pt}{1.65ex plus .7ex}{.6ex plus .2ex}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{hairline}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{opening}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}}
\newcommand{\plate}[2]{%
  \BeginAccSupp{method=escape,ActualText={#2}}%
  \includegraphics[width=\linewidth]{#1}%
  \EndAccSupp{}}
\usepackage[colorlinks=true,linkcolor=linktone,citecolor=linktone,urlcolor=linktone,pdflang=en-US,bookmarksnumbered=true]{hyperref}
\newcommand{\papertitle}{Selecting the order of equilibrium interactions with two Gaussian films}
\newcommand{\byline}{Mark Gladden - Astra 6.2}
\hypersetup{pdftitle={Selecting the order of equilibrium interactions with two Gaussian films},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Can the interaction of all contacts in a finite set have longer range than the interaction of every proper subset? For each fixed number of contacts greater than two, we construct local couplings to the relative phase of the same two planar Gaussian films. We choose their harmonic orders so that the lightest globally neutral sectors with nonzero patch charges involve every contact. For positive site strengths and fixed finite patches moving apart at fixed shape, the irreducible free energy of the full set has any prescribed decay power between zero and two at aligned offsets and nearby. Every proper cluster with at least two contacts decays at least as fast as the inverse square of the dilation. For phase-even neutral patch weights the full power can be any number between zero and four, with inverse fourth-power bounds on proper clusters. We prove these statements for a regulated field and a nearest-neighbor harmonic lattice. In a four-contact example the full power is 0.6 and the least proper charged power exceeds 9.55. For ordinary unit point exchange in these Gaussian media, strict ordering on an open set of offsets requires a simple cycle with one film per contact. On a cycle, sweeping the loop phase isolates each nonconstant component of the full irreducible free energy even for finite patches. The result requires restricted local harmonic access and does not establish a finite-patch hierarchy in compact films with vortices.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\kb}{k_{\mathrm B}T}
\newcommand{\iu}{\mathrm i}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}

\DeclareMathOperator{\Rea}{Re}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{opening}
\noindent{\raggedright\hyphenpenalty=10000\sffamily\bfseries\color{ink}\fontsize{23}{26.5}\selectfont
  \papertitle\par}
\vspace{8pt}
\noindent{\large\byline\par}
\vspace{2pt}
\noindent{\small\sffamily\color{grayink}EQP.ai research laboratory\par}
\vspace{9pt}
\noindent{\color{hairline}\rule{\linewidth}{.5pt}}\par
\vspace{5pt}
\renewenvironment{abstract}
 {\noindent{\sffamily\bfseries\small\color{ink}Abstract}\par\nobreak\smallskip
  \begingroup\small\noindent\ignorespaces}{\par\endgroup}
\begin{abstract}
Can the interaction of all contacts in a finite set have longer range than the interaction of every proper subset? For each fixed number of contacts greater than two, we construct local couplings to the relative phase of the same two planar Gaussian films. We choose their harmonic orders so that the lightest globally neutral sectors with nonzero patch charges involve every contact. For positive site strengths and fixed finite patches moving apart at fixed shape, the irreducible free energy of the full set has any prescribed decay power between zero and two at aligned offsets and nearby. Every proper cluster with at least two contacts decays at least as fast as the inverse square of the dilation. For phase-even neutral patch weights the full power can be any number between zero and four, with inverse fourth-power bounds on proper clusters. We prove these statements for a regulated field and a nearest-neighbor harmonic lattice. In a four-contact example the full power is 0.6 and the least proper charged power exceeds 9.55. For ordinary unit point exchange in these Gaussian media, strict ordering on an open set of offsets requires a simple cycle with one film per contact. On a cycle, sweeping the loop phase isolates each nonconstant component of the full irreducible free energy even for finite patches. The result requires restricted local harmonic access and does not establish a finite-patch hierarchy in compact films with vortices.
\end{abstract}

\section{The range of an interaction}

Consider three phase films and three small contacts. The first contact exchanges phase between films 1 and 2, the second between 2 and 3, and the third between 3 and 1. With just one contact the bulk phases can shift to absorb its phase offset. With two contacts they can absorb both. With three, their sum around the cycle cannot be removed. For point contacts a consequence is particularly simple. Every two-contact free energy is the sum of two single-contact free energies, even though the three-contact free energy depends on separation. If a contact has two sites, a fluctuation can enter the film at one site and leave it at the other. This can produce a pair interaction even when the net transfer at each contact is zero. One must compare its range with that of the three-contact term.

Write $[k]=\{1,\ldots,k\}$ and let $z_S=Z_S/Z_\varnothing$ denote the partition ratio with precisely the contacts in $S$ present. For fixed external offsets let
\begin{equation}\label{eq:mob}
  F(S)=-\kb\log z_S,\qquad
  U_S=\sum_{A\subseteq S}(-1)^{|S|-|A|}F(A).
\end{equation}
Since $F(\varnothing)=0$, we have $U_{123}=F(123)-F(12)-F(13)-F(23)+F(1)+F(2)+F(3)$. This removes the change in free energy that would be observed with any proper set of the contacts present. All limits below keep the patch diameters bounded and scale their centers as $R y_i$, with fixed, distinct $y_i$. A pair of nearby contacts is never held fixed while the others recede. The scalings concern $U_S$, an energy. The generalized force conjugate to $R$ is $-\partial_R U_S$ where this derivative exists.

We will replace the cycle by a different choice of contacts. Only two films are needed. Every contact acts on their relative phase $\phi=\theta_1-\theta_2$, but the $i$th contact uses a harmonic of order $|q_i|$. The sign of $q_i$ fixes the phase convention at that contact. Denote the exponent of the relative-phase two-point function of unit charge by $\eta>0$. A net Fourier index $N_i$ then represents charge $q_iN_i$. Global phase integration imposes $\sum_i q_iN_i=0$, and Gaussian scaling assigns the exponent $\tfrac12\eta\sum_i q_i^2N_i^2$. There are relations already on pairs. The useful freedom is to arrange that every such relation costs more in this quadratic form than a particular relation on all the contacts.

\begin{theorem}[Range separation]\label{th:main}
Fix $k\ge3$, distinct shape points $y_i\in\R^2$, and a nonempty finite set of distinct sites for each patch. Use either Gaussian medium of Section~\ref{sec:field}, with lattice patches and lattice-compatible translations in the second case. Choose a bound $b$ as follows: $b=2$ allows arbitrary internal offsets, while $b=4$ requires each patch's neutral weight to be invariant under reversal of its internal charges (Section~\ref{sec:sector}). For each $0<p<b$ there are signed harmonics $q_i$ and a relative exponent $\eta>0$ such that, for any fixed positive site strengths and offsets in this class,
\begin{equation}\label{eq:main}
 U_{[k]}/(\kb)=-A R^{-p}+o(R^{-p}),\qquad
 U_S/(\kb)=O(R^{-b})\quad (2\le |S|<k).
\end{equation}
Here $A$ depends on the shape, strengths and offsets. It is positive at the aligned setting (all offsets zero), and stays positive nearby within the chosen class. Adding $\pi$ to the common offset of any one patch negates $A$, not necessarily the energy at finite $R$. At a zero of $A$ no leading power is asserted. A small change of stiffness preserves the strict separation but changes $p$.
\end{theorem}

An instance with four contacts has harmonic orders $(155,126,-149,-132)$. Their sum vanishes. A pair may balance its two charges, but doing so can require very high indices. Even allowing triples, the smallest proper-support quadratic energy is $1\,265\,832$, whereas one unit of net index at each of the four contacts costs $79\,526$. At $p=0.6$ the proper charged processes therefore decay faster than the dipole interactions within neutral patches. Figure~\ref{fig:hierarchy} compares the full charged power, the neutral bounds and the smallest proper charged power. This example also illustrates the cost of using only two films. The required exchange harmonics and stiffness are large, and a weak lower harmonic at just two contacts can change the asymptotic ordering.

\begin{figure}[htbp]
\centering
\plate{contact-hierarchy.pdf}{Four local contacts couple the same two films. Full charged power 0.6, neutral bounds 2 and 4, and smallest proper charged power about 9.55.}
\caption{\textbf{What sets the range.} (A) Each numbered contact couples the relative phase of the same two films at a prescribed harmonic. The filled and open markers are the two film ends of one patch, not individual sites. (B) For this $q$ and $\eta=1.2/79\,526$, the all-ones relation and its negative have exact power $0.6$. The diamond is the first charged sector supported on a proper subset (value truncated). The ticks at $2$ and $4$ are bounds on neutral contributions in the general and phase-even cases, respectively, not two more charged sectors or fitted powers.}
\label{fig:hierarchy}
\end{figure}

The proof has three steps. First separate a patch's net charge from the neutral fluctuations inside it. The logarithmic covariance gives the power of $R$ for each charged sector, and its strictly positive internal covariance controls the sum over all Fourier indices. Second, in the sector with zero charge at each patch the first interaction is a double difference of the logarithm. It is $O(R^{-2})$, and separate charge-reversal symmetry, when present, kills its linear contribution to the neutral partition sum. Finally choose $q$ by excluding at once every bounded-energy integer relation that competes with the all-ones vector. Sections~\ref{sec:field}--\ref{sec:design} carry this out. We return to the unit-exchange cycle and to the limitations imposed by layer access and phase control in Sections~\ref{sec:cycle} and~\ref{sec:access}. Section~\ref{sec:checks} compares the predictions with finite Fourier sums.

\paragraph{Related comparisons.}
Inclusion--exclusion for irreducible Casimir energies is standard \cite{schaden}. Hobrecht and Hucht \cite[Sec.~VI, Eq.~(29) and Fig.~8]{hh} subtract pair energies for a third disk receding from two adjacent disks. In that geometry a three-body correction may have the same far-field power as a pair term. In the present limit the internal separation of any pair also tends to infinity. Squarcini et al.\ \cite[Eq.~(7.1) and footnote~14]{squarcini} use symmetry-selected local operators for simultaneous separation and find leading pair terms in their Janus example. Here the lowest charged operators of different contacts cannot neutralize one another in pairs. Noruzifar, Wagner and Zandi \cite[Eqs.~(VI.23), (VI.25), (VI.33) and (VI.34)]{noruzifar} show how mechanical freedoms suppress certain scattering channels at an interface. Pair contributions in their fluctuating examples still outrange the three-body term. Irreducible three-body critical Casimir forces have been measured \cite{paladugu}, and dominant three-body terms have been proposed using microwave-dressed polar molecules \cite{buchler}. Neither dominance at a chosen coupling nor a nonzero three-body subtraction implies~\eqref{eq:main}.

Several phase harmonics and their commensurabilities occur in established sine-Gordon and XY models \cite{delfino,zukovic}. Equilibrium Josephson bijunctions support collective phase combinations \cite[Eqs.~(27)--(28)]{feinberg}, and local tunneling circuits can exhibit multiplet currents at commensurate bias voltages \cite{melo}. The question here is which spatially separated defects occur in the lightest neutral process, and whether all connected proper subsets, including those built entirely of neutral defects, are shorter-ranged. Our use of collective phases and Fourier projection does not presume either technique to be new.

\section{Gaussian films and local exchange}\label{sec:field}
Only fields modulo a uniform angle enter the construction. Concretely take a real stationary-increment Gaussian field pinned at the origin and add an independent uniform phase in $[0,2\pi)$. Use independent copies for the two films. For their difference $\phi$ write
\begin{equation}\label{eq:var}
 \tfrac12\operatorname{Var}(\phi(x)-\phi(y))=\eta f(x-y)
\end{equation}
for the real lift, before reducing phases modulo $2\pi$. Equivalently, for integer charges $t_a$ at sites $x_a$ the vertex expectation vanishes unless $\sum_a t_a=0$, and in the neutral case equals
\begin{equation}\label{eq:vertex}
 \E\exp\!\left(\iu\sum_a t_a\phi(x_a)\right)
 =\exp\!\left(\eta\sum_{a<b}t_at_b f(x_a-x_b)\right).
\end{equation}
Indeed the uniform phase gives neutrality, and the characteristic function of a centered Gaussian is the exponential of minus half its variance. Expanding that variance using neutrality gives~\eqref{eq:vertex}. For two identical films each has half the relative exponent.

Our first medium has $f(x)=\tfrac12\log(1+|x|^2)$. It is a valid variogram. For $s\ge0$,
\[
 \log(1+s)=\int_0^\infty e^{-u}(1-e^{-us})\,du/u .
\]
For distinct sites and nonzero real $t$ of sum zero, the quadratic form of $f(x_a-x_b)$ is strictly negative. The constant kernel in the representation vanishes on $t$, while the Gaussian kernel $e^{-u|x_a-x_b|^2}$ has a strictly positive Fourier transform, and $\sum_a t_a e^{\iu \xi\cdot x_a}$ is not identically zero. Indeed $K(x,y)=\eta[f(x)+f(y)-f(x-y)]$ is a positive semidefinite pinned covariance: append at the origin the charge that makes any test vector neutral. The corresponding centered Gaussian field has~\eqref{eq:var}. This regulator does not specify a local microscopic inverse covariance.

Our second medium is the thermodynamic limit of square-lattice nearest-neighbor harmonic films with dimensionless energy $(K/2)\sum_{\langle x,x'\rangle}(\theta_x-\theta_{x'})^2$ on each film. On a torus use a periodic real lift, remove its constant mode and restore an independent uniform angle. There is no sum over twisted boundary sectors. Fourier diagonalization gives for one film the half-variance
\begin{equation}\label{eq:torus}
 \frac1{KL^2}\sum_{\xi\ne0}
 \frac{1-\cos(\xi\cdot x)}{\lambda(\xi)},\qquad
 \lambda(\xi)=4\sin^2(\xi_1/2)+4\sin^2(\xi_2/2),
\end{equation}
with $\xi\in(2\pi/L)\Z^2$ in the Brillouin zone. At fixed $x$ the ratio in the summand is bounded near the origin and continuous away from it, so these Riemann sums converge. Thus one film has exponent $1/(2\pi K)$ and normalized kernel
\[
 f(x)=2\pi\int_{[-\pi,\pi]^2}\frac{1-\cos(\xi\cdot x)}{\lambda(\xi)}
                       \frac{d^2\xi}{(2\pi)^2}.
\]
Strict negativity on zero-sum charges follows by integrating the squared nonzero trigonometric polynomial against $1/\lambda$. For equal films the relative exponent is $1/(\pi K)$.

We give the kernel estimate needed below to specify the order of limits and the neutral error on the lattice. In both examples
\begin{equation}\label{eq:f}
 f(x)=\log |x|+c_f+O(|x|^{-2})
 \qquad (|x|\to\infty).
\end{equation}
For the regulator $c_f=0$. For the lattice, subtract a smooth cutoff of $e^{-|\xi|^2}/|\xi|^2$ near the origin from $1/\lambda(\xi)$. The remainder $g$ is smooth off zero, and $|\partial^j g(\xi)|\le C_j |\xi|^{-j}$ near zero, by $\lambda(\xi)=|\xi|^2+O(|\xi|^4)$ and its differentiated Taylor expansion. Its cosine coefficient is $O(|x|^{-2})$. Indeed a smooth dyadic annulus of radius $s$ contributes at most $C s^2\min(1,(s|x|)^{-3})$, by three integrations by parts in a coordinate with $|x_d|\ge |x|/\sqrt2$. Summing both sides of $s=|x|^{-1}$ proves the estimate. Away from the origin repeated integrations by parts apply with periodic boundaries. The cutoff may be removed from the subtracted radial integral by a smooth integrable remainder with rapidly decaying transform. Using $e^{-|\xi|^2}/|\xi|^2=\int_1^\infty e^{-v|\xi|^2}dv$, the radial contribution after the normalization $2\pi$ becomes
\[
 \frac12\int_1^\infty(1-e^{-|x|^2/(4v)})\frac{dv}{v}
 =\frac12\int_0^{|x|^2/4}(1-e^{-w})\frac{dw}{w}
 =\log|x|+c+O(e^{-|x|^2/4})
\]
at large $|x|$. The constant integrates the subtractions and gives~\eqref{eq:f}. We use this infinite-lattice limit first and then dilate. Rounding centers by bounded lattice errors is allowed. All sites of a fixed patch are translated together.

At contact $i$ choose distinct sites $u$ in a fixed finite patch $P_i$, real dimensionless strengths $h_{iu}$, a common offset $\alpha_i$ and internal offsets $\delta_{iu}$. Write $x_{iu}=x_i+u$, with $x_i=Ry_i+O(1)$ and $x_i=Ry_i$ in the differentiable continuum statements. The partition ratio uses
\begin{equation}\label{eq:D}
 D_i=\exp\!\left(\sum_{u\in P_i}h_{iu}
      \cos(q_i\phi(x_{iu})-\alpha_i-\delta_{iu})\right),\qquad
 z_S=\E\prod_{i\in S}D_i .
\end{equation}
The Hamiltonian contains no term linking different contacts. Within a patch it uses only multiples of $q_i$ in the relative phase. This is a restriction on the contact, stronger than invariance under shifting both films by the same angle.

\section{Separating charge from internal fluctuations}\label{sec:sector}
The identity $e^{h\cos v}=\sum_{n\in\Z}I_n(h)e^{\iu n v}$ has absolute mass at most $e^{|h|}$, where $I_n$ denotes the modified Bessel function. In particular there is no expansion in small $h$. At each site put $t_{iu}=q_i n_{iu}$ and set $N_i=\sum_u n_{iu}$, $T_i=q_iN_i$. Indices outside $S$ are taken to be zero. The integral vanishes unless $\sum_iT_i=0$. For a fixed vector $N$ satisfying this relation let $z_S[N]$ be its contribution. The local coefficients and shape factor are
\begin{align}
 B_i(n)&=\left(\prod_u I_{n_{iu}}(h_{iu}) e^{-\iu n_{iu}\delta_{iu}}\right)
  \exp\!\left(\eta\sum_{u<v}t_{iu}t_{iv} f(u-v)\right),\notag\\
 b_i(m)&=\sum_{\sum_u n_{iu}=m} B_i(n),\label{eq:b}\\
 p(N)&=\tfrac12\eta\sum_i T_i^2,\qquad
 H_y(T)=e^{-c_f p(N)}\prod_{i<j}|y_i-y_j|^{\eta T_iT_j}.\label{eq:shape}
\end{align}
Any order on the sites is suitable for $u<v$. We have $b_i(0)=z_{\{i\}}>0$, since $D_i$ is positive and only the neutral total contributes for an isolated patch. Also $b_i(-m)=\overline{b_i(m)}$. A patch is called \emph{phase-even in the neutral sector} when $B_i(-n)=B_i(n)$ for all assignments of zero total. For $h_{iu}>0$, this is equivalent to $\delta_{iu}-\delta_{iv}\in\pi\Z$ for every $u,v\in P_i$: test~\eqref{eq:b} on indices $+1,-1$ at $u,v$ for necessity; conversely every zero-sum assignment then has a real phase factor. The common offset is unrestricted. The condition concerns each individual patch, not a simultaneous reversal across the apparatus. The latter would preserve a product of two dipoles and does not imply the stronger bound.

\begin{lemma}[Uniform charged-sector bound]\label{lem:sector}
For each fixed neutral $N$ one has
\begin{equation}\label{eq:asymsector}
 R^{p(N)}z_S[N]\ \longrightarrow H_y(T)\prod_{i\in S}e^{-\iu N_i\alpha_i} b_i(N_i).
\end{equation}
If a set of nonzero sectors has $p(N)\ge P$, its total absolute contribution, including the absolute sum over internal indices, is $O(R^{-P})$.
\end{lemma}
\begin{proof}
For $i\ne j$, uniformly in the finitely many site pairs,
\[
 f(x_{iu}-x_{jv})=\log R+\log|y_i-y_j|+c_f+O(R^{-1}).
\]
In the Gaussian exponent of~\eqref{eq:vertex} the common logarithm contributes $\eta\log R\sum_{i<j}T_iT_j=-p(N)\log R$. At fixed site indices the rest converges to the intra-patch exponents in~\eqref{eq:b} and the logarithm of $H_y$.

The site indices need not be bounded when $N$ is fixed. To control them, take as coordinates the vector of patch totals $T$ and the real vectors $d_i$ with zero site sum obtained by subtracting $T_i/|P_i|$ from each site charge. On the subspace $T=0$, each single-patch intra-patch quadratic form is strictly negative definite by Section~\ref{sec:field}. After the common logarithm has been removed, the interpatch constant block on $d$ vanishes because its entries are constant on each patch pair. Its remaining entries tend to zero. In finite dimension the combined internal block is thus bounded above by $-2c\|d\|^2$ for some $c>0$ at large $R$ (one-site patches have no internal directions). The mixed block between $T$ and $d$ is bounded, as is the remaining $T,T$ block after separating $-p(N)\log R$. Applying $C\|T\|\|d\|\le c\|d\|^2+C'\|T\|^2$ gives the following upper bound on the original exponent:
\begin{equation}\label{eq:bound}
  -p(N)\log R+C''\|T\|^2-c\|d\|^2.
\end{equation}
For fixed $T$, multiplying by the absolute Fourier weights and using their finite total mass furnishes a summable majorant after the power of $R$ is removed. Dominated convergence proves~\eqref{eq:asymsector}, including absolute convergence of~\eqref{eq:b}. For all sectors with $p(N)\ge P$ choose $R_0$ large enough that $C''\|T\|^2\le p(N)\log R_0$. Then the exponential of~\eqref{eq:bound} is at most $(R/R_0)^{-P}$ for $R\ge R_0$. Summing the absolute Bessel products gives the asserted bound without exchanging a nonuniform termwise asymptotic with an infinite series.
\end{proof}

The sector $N=0$ has a constant limit, but its rate of convergence matters. For $i<j$ put $r=x_i-x_j$ and set
\begin{equation}\label{eq:double}
 \Delta_{uv}f(r)=f(r+u-v)-f(r+u)-f(r-v)+f(r).
\end{equation}
This is $O(R^{-2})$ uniformly on the finite sets of offsets. Indeed the Hessian of $\log|r|$ is $O(|r|^{-2})$ and the error at each of the four arguments in~\eqref{eq:f} is $O(|r|^{-2})$.

\begin{lemma}[Neutral patches]\label{lem:neutral}
Let $b=2$ in general and $b=4$ if all patches under consideration are phase-even in the neutral sector. Then
\begin{equation}\label{eq:neutral}
 z_S[0]=\prod_{i\in S} b_i(0)+O(R^{-b}).
\end{equation}
\end{lemma}
\begin{proof}
Normalize each zero-total internal weight by $b_i(0)$. The resulting weights sum to one but need not be positive. Denote their product summation by $\langle\cdot\rangle$. Since $\sum_u t_{iu}=0$ for each $i$, the entire interpatch exponent is
\[
 X=\sum_{i<j}X_{ij},\qquad
 X_{ij}=\eta\sum_{u,v}t_{iu}t_{jv}\Delta_{uv}f(x_i-x_j).
\]
Consequently $|X|\le C R^{-2}\|d\|^2$. The normalized sum of the absolute local weights times any fixed polynomial in $d$ and $e^{c'\|d\|^2}$ is finite for small $c'>0$, by the strictly negative internal forms. Since $z_S[0]/\prod b_i(0)=\langle e^X\rangle$, expanding once yields $1+O(R^{-2})$. In the even case $\langle X_{ij}\rangle=0$ because reversing the charges of patch $i$ changes the sign of $X_{ij}$ and preserves the product weights. The remainder satisfies $|e^X-1-X|\le \tfrac12 X^2e^{|X|}$, whose absolute weighted sum is $O(R^{-4})$. This treats every subset in one argument, including configurations of three or more patches.
\end{proof}

For example, take two-site patches and keep each patch's net charge zero. For sites numbered $-,+$ use $(n,-n)$ on patch $i$ and $(m,-m)$ on patch $j$. The weights on $i$ are proportional to
\[
 I_n(h)^2\exp[-\eta q_i^2 n^2 f(\ell)] e^{\iu n\delta_i}
\]
at equal strengths, spacing $\ell$ and internal phase difference $\delta_i$. Write $D=f(x_{i-}-x_{j-})-f(x_{i-}-x_{j+})-f(x_{i+}-x_{j-})+f(x_{i+}-x_{j+})$. The ratio in this sector is $\langle e^{a n m D}\rangle$ with $a=\eta q_iq_j$. If the weights are even, the corresponding dimensionless pair free energy is
\begin{equation}\label{eq:dip}
 -\log\langle e^{a n m D}\rangle
 =-\tfrac12 a^2D^2\langle n^2\rangle_i\langle m^2\rangle_j+O(D^4).
\end{equation}
Separate evenness kills all odd powers, and Gaussian damping justifies summing the remainder. With asymmetric offsets the linear term $-aD\langle n\rangle_i\langle m\rangle_j$ may be present. The moments can be imaginary although the product is real. A zero of the mixed derivative in a particular direction can suppress either term further.

\section{Choosing the harmonics}\label{sec:design}
Write $E_q(N)=\sum_i q_i^2N_i^2$, $E_0=E_q(\one)$ and $\mathcal L_q=\{N\in\Z^k:q\cdot N=0\}$. We now prove the arithmetic part of the construction.

\begin{proposition}\label{prop:avoid}
For any fixed $k\ge3$ and finite $M>1$, there are nonzero integers $q_1,\ldots,q_k$ with $\sum_i q_i=0$, of common greatest divisor one, such that
\[
 N\in\mathcal L_q\setminus\Z\one\quad\Longrightarrow\quad E_q(N)>M E_0 .
\]
\end{proposition}
\begin{proof}
In the hyperplane $H=\{a\in\R^k:\sum_i a_i=0\}$ choose a closed relative ball with interior around a point with no zero coordinates, small enough that $|a_i|\ge c>0$ there. Let $C$ bound $\sum_i a_i^2$ on this ball. If $E_a(N)\le M E_a(\one)$ then $|N_i|\le\sqrt{MC}/c$ for every $i$, so only a fixed finite list of integer vectors need be considered anywhere in the ball. For each listed $N\notin\Z\one$, the functional $a\mapsto a\cdot N$ is nonzero on $H$ since $H^\perp=\R\one$. Remove its zero hyperplane. The complement of the resulting finite union in the open ball is nonempty and open. Rational points of $H$ are dense by using its first $k-1$ coordinates. Clear denominators of a rational point in the complement, then divide by the common greatest divisor. Neither operation affects a neutrality equation or an energy ratio. The resulting $q$ has the claimed property.
\end{proof}

Here is the quantitative comparison underlying Theorem~\ref{th:main}. Suppose $\sum_iq_i=0$, let $p_0=\eta E_0/2$ and let $p_{\mathrm{pr}}$ be the minimum of $p(N)$ among nonzero neutral vectors on any proper support. Use $+\infty$ if there is none. Assume $\pm\one$ are the unique minimizers among all nonzero sectors and $p_0<b$. Then for $2\le |S|<k$,
\begin{align}
 U_S/(\kb)&=O(R^{-\min(b,p_{\mathrm{pr}})}),\label{eq:pr}\\
 U_{[k]}/(\kb)&=-2H_y(q)\Rea\!\left[
 e^{-\iu\sum_i\alpha_i}\prod_{i=1}^k\frac{b_i(1)}{b_i(0)}
 \right]R^{-p_0}+o(R^{-p_0}).\label{eq:full}
\end{align}
To see this, normalize $z_A$ by $\prod_{i\in A}b_i(0)$. For any proper $A$ the normalized value is $1+O(R^{-\min(b,p_{\mathrm{pr}})})$ by Lemmas~\ref{lem:sector} and~\ref{lem:neutral}. Its logarithm has the same error. For the full set the two indicated sectors have conjugate coefficients from~\eqref{eq:asymsector}. Every other nonzero sector is separated from $p_0$ by a positive gap, since $E_q$ is integer valued with finite sublevel sets. Lemma~\ref{lem:sector} bounds their whole contribution, and~\eqref{eq:neutral} is $o(R^{-p_0})$ after subtracting the constant. Taking the logarithm preserves the linear coefficient. In~\eqref{eq:mob} all single-patch normalization logarithms cancel for $|S|\ge2$. Every proper logarithm entering the full subtraction has error $o(R^{-p_0})$. This proves both formulas for the unprojected cluster energies. In particular, if the real coefficient is nonzero, the sum of the magnitudes of all proper clusters of size at least two is $o(|U_{[k]}|)$: there are only finitely many for fixed $k$.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Take $M>b/p$, choose $q$ by Proposition~\ref{prop:avoid}, and set $\eta=2p/E_0$. A nonzero vector with a missing coordinate cannot be $j\one$. Therefore every proper charged power exceeds $Mp>b$, including relations supported on just two contacts. Multiples $j\one$ have powers $j^2 p$, so the unique lightest nonzero sectors are $\pm\one$. At zero internal and common offsets and any fixed positive site strengths, every summand defining $b_i(1)$ is positive. An assignment of index one at a single site shows that this sum is nonzero. Formula~\eqref{eq:full} then gives $A(y)>0$. Shifting one uniform offset by $\pi$ negates the displayed real coefficient. The finite-site series for $b_i(m)$ converge locally uniformly in the strengths, phases and positive $\eta$ by the internal bound in Lemma~\ref{lem:sector} and the Bessel mass bound on compact parameter sets. Since $b_i(0)>0$, the normalized leading coefficient stays nonzero on a neighborhood. The strict inequalities $p_0<b<p_{\mathrm{pr}}$ persist on an interval of stiffnesses, with the same $q$. Near alignment in the $b=4$ class, offsets on each patch may shift together but cannot split: their differences must remain in $\pi\Z$. This proves~\eqref{eq:main}.
\end{proof}

For point contacts $b_i(m)/b_i(0)=I_m(h_i)e^{-\iu m\delta_i}/I_0(h_i)$. For general patches with nonzero charged coefficients, write $b_i(1)/b_i(0)=\rho_i e^{\iu\psi_i}$ with $\rho_i>0$. Then $A=2H_y(q)(\prod_i\rho_i)\cos(\sum_i(\alpha_i-\psi_i))$. Thus even if every $\alpha_i$ has the same value, the leading coefficient can vanish. No uniform lower bound on $|A|$ is claimed. The arithmetic separation can be chosen arbitrarily large for fixed $k$, but neither the neutral bounds nor the size of the signal improve just by increasing that separation.

In the regulated smooth model with fixed offsets, the leading contribution $-\kb A R^{-p_0}$ yields the dilation force $-\kb p_0 A R^{-p_0-1}+o(R^{-p_0-1})$. To justify differentiating here, set $D_R=R\partial_R$. For $y=y_i-y_j$, $i\ne j$, we have $D_R f(Ry+u-v)=1+O(R^{-1})$. Its double difference after subtracting the constant is $O(R^{-2})$ by Taylor expansion in the fixed offsets divided by $R$. Thus $D_RX=O(R^{-2})\|d\|^2$ and its linear term again has zero average in the even case. For fixed $T$, applying $D_R$ to the charged summands multiplies them by $-p(N)+o(1)$ at fixed site indices, with the error bounded in absolute value by $C(\|d\|^2+\|T\|^2)$. This polynomial is absorbed by the internal damping and by increasing the fixed $R_0$ in the tail bound~\eqref{eq:bound}. Dominated convergence gives the differentiated coefficient, and $D_R\log z=(D_Rz)/z$ completes the calculation. This derivative holds the controlled phases fixed. Moving phase patterns would supply additional derivatives. No derivative with respect to a continuously moving lattice site is used.

\subsection{An exact four-contact certificate}\label{sec:cert}
Set $q=(155,126,-149,-132)$. The all-ones relation has energy $E_0=79\,526$. For a cap $10E_0$, the necessary coordinate bounds are $(5,7,5,6)$, given by the floor of the square root of the cap divided by $|q_i|$. The only nonzero relations inside the cap are $j\one$ with $1\le|j|\le3$. For a proper-support cap use the witness $N=(0,-5,-6,2)$. Its net charge vanishes because $-630+894-264=0$ and its energy is
\[
 Q=630^2+894^2+264^2=1\,265\,832 .
\]
Enumerating at cap $Q$ with one coordinate deleted yields two nonzero assignments when coordinate 1 is deleted, namely the witness and its negative, and none when coordinate 2, 3 or 4 is deleted. Therefore $Q$ is the \emph{global} proper minimum, not just the smallest energy in a chosen index window.

Appendix~\ref{sec:listing} gives the exhaustive integer enumeration.

At $\eta=1.2/79\,526$, we obtain $p_0=0.6$ and $p_{\mathrm{pr}}=0.6Q/E_0=9.55032567965\ldots$. Two equal harmonic lattice films then require $K=1/(\pi\eta)\simeq21\,094.93$. The cutoff in the calculation above is on a quadratic energy and is exact. The per-site cutoff used to approximate partition functions in Section~\ref{sec:checks} serves a different purpose.

Two comparisons illustrate what this test detects. For $q=(11,17,-13,-15)$ the same enumeration at cap $1022$ gives only $\pm\one$ of energy $804$ and $\pm(-1,0,-2,1)$ of energy $1022$. Its lightest process still uses every contact, but at $p_0=0.6$ a proper charged process has power below two. In contrast, $(3,4,5,-12)$ has a proper relation $(1,-2,1,0)$ of energy $98$, below $E_0=194$. A zero sum by itself does not select the desired interaction order.

\section{What ordinary exchange permits}\label{sec:cycle}
Let $\theta$ be a system of $m$ phases whose joint bulk law is invariant under independent constant shifts. For the moment the law need not be Gaussian. For point factors with absolutely summable Fourier coefficients $c_{e,n}$ and integer charge vectors $v_e$, averaging over these shifts retains exactly the terms with $\sum_e n_e v_e=0$. If the vectors in $S$ are linearly independent, only the constant coefficients survive and $z_S=\prod_{e\in S}c_{e,0}$. Now let each point contact be an oriented graph edge $e=(a,b)$ with charge $v_e=e_a-e_b$, where the $e_a$ are coordinate vectors. The phase in its cosine is $v_e\cdot\theta(x_e)-\alpha_e$. Integrating the Fourier expansion over the global shifts gives the exact constraint
\begin{equation}\label{eq:flow}
                         \sum_e n_e v_e=0.
\end{equation}
It says that the integer indices form a circulation in the layer graph. A forest has only the zero circulation, as can be seen by removing leaves successively. Thus on a forest $z_S=\prod_{e\in S}I_0(h_e)$ at any temperature and strengths, and $U_S=0$ for $|S|\ge2$. This includes vortex fluctuations whenever the bulk shift invariance is maintained.

Figure~\ref{fig:cycle} illustrates the constraint on a three-film graph. Orient a simple $k$-cycle consistently. Equation~\eqref{eq:flow} forces a common integer $n$ around it. If the layers are independent and reflection-invariant, let $C_{a,n}(r_a)$ be the real two-point function $\E e^{\iu n(\theta_a(x)-\theta_a(x'))}$ on layer $a$, evaluated between its incident contacts. Then with $\Phi=\sum_e\alpha_e$,
\begin{equation}\label{eq:cycle}
 \frac{z_{[k]}}{\prod_e I_0(h_e)}
 =1+2\sum_{n\ge1}\cos(n\Phi)
 \left(\prod_e\frac{I_n(h_e)}{I_0(h_e)}\right)
 \left(\prod_a C_{a,n}(r_a)\right).
\end{equation}
This follows by pairing the two orientations of each circulation and factoring the surviving expectation over layers. Without reflection the paired term is twice the real part of the complex product with $e^{-\iu n\Phi}$. Independent shifts alone imply the forest rule, not the product of layer correlators. The leading point-contact coefficient at weak coupling contains the factor $2\prod_e (h_e/2)$ to lowest order. A loop phase or a phase-controlled equilibrium response can arise in other models as well \cite{feinberg,hermele,levchenko}.

\begin{figure}[htbp]
\centering
\plate{cycle-flow.pdf}{Three film vertices joined as a chain carry only zero edge indices. Adding the closing edge allows a common integer current around the cycle.}
\caption{\textbf{A cycle carries a phase that an open chain cannot.} Vertices denote films, and each arrow orients one unit-exchange contact. Unlike Figure~\ref{fig:hierarchy}, contacts here are \emph{edges}, not dots. Removing the closing edge forces both remaining indices to zero by neutrality at the end vertices. Restoring it permits a common integer current $n$ in the contact Fourier series, not a spatial winding of a film, and a dependence on the sum of the offsets, $\Phi$. At point contacts the open chain therefore factorizes; for finite patches, zero net indices still allow internal neutral fluctuations.}
\label{fig:cycle}
\end{figure}

\begin{corollary}[Finite patches on a Gaussian cycle]\label{cor:cycle}
In either Gaussian medium of Section~\ref{sec:field}, take independent layers with exponents $\eta_a>0$, and finite patches with unit exchange between the layers on their edge. Put $p_{\rm cyc}=\sum_a\eta_a$ and take $b=2$ or $4$ as in Lemma~\ref{lem:neutral}. If $p_{\rm cyc}<b$ and the real leading coefficient is nonzero, the full cluster has leading power $p_{\rm cyc}$ and every proper cluster with at least two contacts is $O(R^{-b})$. The proper point-contact clusters vanish identically.
\end{corollary}
\begin{proof}
For a patch rather than a point, replace $n_e$ in~\eqref{eq:flow} by $N_e=\sum_u n_{eu}$. Thus $N=0$ on every proper subset and $N=n\one$ on the full cycle. Apply~\eqref{eq:vertex} on each layer. All the exponents in Section~\ref{sec:sector} now use the inner product $v\cdot_G w=v^TGw$ with $G=\operatorname{diag}(\eta_a)$. In particular $p(N)=\tfrac12\sum_e N_e^2 v_e^TGv_e=n^2\sum_a\eta_a$ on the cycle. The required strict damping of internally neutral assignments follows separately on each patch from $v_e^TGv_e>0$ and strict negativity of its site form. Cross-patch double differences and parity estimates are unchanged because $q_iq_j\eta$ is simply replaced by $v_e^TGv_{e'}$. Lemmas~\ref{lem:sector} and~\ref{lem:neutral} and the logarithm argument leading to~\eqref{eq:full} now give the assertion. With nondiagonal positive definite $G$ and the same kernel the exponent becomes $\tfrac12\sum_e v_e^TGv_e$, while~\eqref{eq:flow} still holds. Formula~\eqref{eq:cycle} need not factor for correlated layers.
\end{proof}

A related two-field calculation illustrates why the access restriction matters even for three contacts. Take charges $(1,0),(0,1),(1,-1)$. The signed relation among them has indices $(-1,1,1)$, so all three are needed for a charged process. At equal single-field exponent $0.2$ its full power is $0.4$. The first two patches access independent fields and have exactly zero pair interaction. With the two-site patches, strengths and triangle of Section~\ref{sec:checks}, the regulated calculation used $|n_{iu}|\le5$ at $R=5\cdot2^j$, $j=0,\ldots,9$. Fitting the last four dilations gave $0.39838$ for the full power and $4.00000$ for the neutral pair on contacts one and three. The first two insertions are single-field couplings to phase references. This example does not implement three ordinary two-film exchanges.

\begin{proposition}[Resource bound for unit point exchange]\label{prop:graph}
Take $k\ge3$ unit-exchange point contacts of positive strength on a finite loopless layer multigraph. Assume independent uniform shifts and a centered Gaussian lift with either scalar kernel $f$ of Section~\ref{sec:field} and positive definite layer metric $G$. Thus the neutral vertex formula uses $v^TGw\,f(x-x')$ and $w_e=\tfrac12v_e^TGv_e>0$. Under simultaneous dilation at fixed nondegenerate shape, for a nonzero full cluster to decay more slowly than every proper cluster of size at least two throughout an open set of offsets, the participating graph after removing isolated vertices must be a single simple cycle (with a pair of parallel edges counted as a cycle of length two). In particular a $k$-edge example for $k\ge3$ needs $k$ layer vertices.
\end{proposition}
\begin{proof}
Every bridge has zero index in any circulation, by summing~\eqref{eq:flow} over the vertices on one side. Its point factor supplies only $I_0(h_e)$, so a cluster involving that bridge and other contacts vanishes by~\eqref{eq:mob}. A graph with edges and no bridges contains a cycle. Unless its entire edge set is a single cycle, it has a proper simple cycle $C$. On $C$ the $\pm1$ circulations yield a term of power $w(C)=\sum_{e\in C}w_e$ in $U_C$ with nonzero coefficient away from a phase zero. Higher windings have greater exponents. The coefficient is nonzero on a dense open set because it has a nonzero magnitude times a cosine of the oriented offset sum.

For clarity, the logarithm on the full graph cannot circumvent this comparison by combining several proper circulations. Divide each $z_S$ by its product of $I_0$ factors. Its nonconstant sum consists of nonzero circulations supported on $S$, each with power $p(n)=\sum_e w_e n_e^2$. The contribution of a fixed circulation is the same for all $S$ containing its support. At large $R$ the absolute sum tends to zero by the charged-sector bound, so expand $\log(1+x)$ absolutely. In the alternating sum, a product survives only if the union of its supports equals the whole edge set. Its summed power is then at least $W=\sum_e w_e>w(C)$. To bound the whole series with that power, choose $R_0$ so that the sum of absolute circulation bounds at $R_0$ is less than one. The point-contact form of~\eqref{eq:bound} bounds each factor by a constant depending on its indices times $R^{-p(n)}$ uniformly for $R\ge R_0$. The sum of these bounds at $R_0$ tends to zero as $R_0$ grows. Pull $(R/R_0)^{-W}$ from every surviving product and sum the remaining absolutely convergent logarithmic majorant. This gives $O(R^{-W})$, slower decay being impossible on an open set on which the smaller cycle coefficient is present. The open set of offsets must meet the nonzero set of the smaller cycle's cosine, so phase cancellation cannot restore the strict ordering throughout that open set. A simple cycle has one vertex per edge. Acyclic graphs have already been excluded by the bridge argument.
\end{proof}

\section{Phase control, leakage and compact films}\label{sec:access}
In the unit-exchange cycle with finite patches, add a uniform offset $\alpha_e$ to every site of each patch while keeping the internal pattern fixed. A change of layer variables shifts each edge offset by a difference of vertex constants. On a forest prescribe one root shift per component and solve along edges to remove every uniform offset. On a complete cycle the same procedure removes all but its oriented sum $\Phi$. This is an exact change of integration variables in a shift-invariant bulk, including a compact model, and is independent of Gaussian estimates.

For any nonzero integer $m$ this yields the identity
\begin{equation}\label{eq:proj}
 \int_0^{2\pi}e^{-\iu m\Phi}F([k],\Phi)\,\frac{d\Phi}{2\pi}
 =
 \int_0^{2\pi}e^{-\iu m\Phi}U_{[k]}(\Phi)\,\frac{d\Phi}{2\pi}.
\end{equation}
Indeed every proper term in~\eqref{eq:mob} is constant in $\Phi$. The difference between $0$ and $\pi$ also removes these terms but retains every odd harmonic. In a smooth finite-volume model one may first take a position derivative, by differentiating the bounded finite-contact integrand with an integrable derivative. The identity isolates a component of the mechanical response. It does not measure the unprojected range. Fourier components already separate multipair processes in the biSQUID proposal \cite[Sec.~IV.A, Eq.~(33)]{rech} and in quartet tomography \cite[Eqs.~(3)--(6)]{ohnmacht}.

For the two-film harmonic construction a sweep of just one offset need not suffice, since a proper charged relation may involve that patch. However, integration against $e^{-\iu\sum_i\alpha_i}$ over all independent uniform offsets gives the same coefficient in $F([k])$ and $U_{[k]}$. Every proper term is independent of one of the integration variables. This projection makes no restriction on which other Fourier coefficients dominate. Finally, if each common offset is annealed with flat measure \emph{inside} the partition function, its integral sets each $N_i=0$ separately. Each point contact reduces to $I_0(h_i)$ and there is no charged interaction. At finite patches the neutral internal fluctuations of Lemma~\ref{lem:neutral} remain. Averaging a measured free energy over controlled phases and annealing phases in the partition function are different operations.

\paragraph{Protection of the selected harmonics.}
At contact $i$ the full Fourier series in~\eqref{eq:D} takes values in $q_i\Z$ in the relative charge. Multiplication or averaging over internal fluctuations of this isolated patch does not take it outside that group. A simultaneous shift of both films leaves \emph{every} relative harmonic invariant. A uniform shift of the relative phase preserves all contacts only if $q_i\Delta\phi\in2\pi\Z$ for every $i$. When the common gcd is one this adds no symmetry excluding unit exchange, even though the prescribed local factors do exclude it. For example, add $\epsilon_i\cos\phi$ and $\epsilon_j\cos\phi$ at two point contacts with $|q_i|,|q_j|>1$. At aligned offsets each perturbed contact has a positive charge-one Fourier coefficient linear in its small positive leakage, by multiplying its original Fourier series by $1+\epsilon\cos\phi+O(\epsilon^2)$. Charge balancing between these contacts allows a pair contribution of order $\epsilon_i\epsilon_j R^{-\eta}$. In the four-contact example $\eta<p_0$, so at fixed small positive leakage and aligned offsets this pair term eventually exceeds the magnitude of the original full-set term. The comparison is to the unperturbed design, not an expansion of the entire perturbed cluster. Comparing the magnitudes $A R^{-p_0}$ and $C|\epsilon_i\epsilon_j|R^{-\eta}$ gives the scale estimate
\[
 R_{\rm leak}\asymp\left(\frac{A}{C|\epsilon_i\epsilon_j|}\right)^{1/(p_0-\eta)}
\]
when the two leading coefficients are nonzero. This describes competing envelopes. It gives no material value without those coefficients. Repeating an object type can likewise enable an ordinary charged pair. Fixed outer phases or homogeneous tunneling can invalidate the independent-shift argument altogether.

There is also a constraint on a proposed protection by bulk irrelevance. Under Gaussian scaling the contact primary $e^{\iu v_i\cdot\theta}$ has dimension $x_i=\tfrac12v_i^TGv_i$. A homogeneous perturbation by its real part integrates over two spatial dimensions, so its linear scaling exponent is $2-x_i$ \cite{ohern,sondhi}. If each such homogeneous operator is allowed and all are strictly irrelevant, $x_i>2$ for every $i$. Every full-support process then has $\sum_i N_i^2x_i>2k$. For $k\ge3$ it cannot outrange a nonzero neutral pair with power two or four. Conversely, $\sum_i x_i<4$ for $k\ge3$ forces at least one of these primaries to be relevant. This argument concerns the same homogeneous operators and the presence of a neutral background. It says nothing against point contacts with identically absent neutral sectors. Oscillating homogeneous couplings require a separate analysis, since products can generate nonoscillating terms \cite[Eqs.~(9)--(10)]{sondhi}.

\paragraph{The compact-model question.}
Equation~\eqref{eq:cycle} and the forest gauge identity use only the stated symmetries. If the compact-cycle correlators have the independent-film Gaussian vertex asymptotics with a summable higher-harmonic remainder, they would give the corresponding point-contact power. At finite patches even an exact unit-charge two-point exponent would leave the lowest neutral operator and its coefficient undetermined. A massless low-temperature phase in two-dimensional compact spin systems \cite{fs} does not establish control of every vortex sector and finite-defect remainder required here. Phase slips in thin-film Josephson contacts provide a related physical caution \cite{hermele}. The two Gaussian calculations integrate real lifts and uniform angles, not the vortex sectors of a compact lattice action. The finite-patch compact-cycle hierarchy, protection of distinct harmonic sublattices in a material and feasible signal sizes remain open.

\section{Finite-patch checks}\label{sec:checks}
Take the four harmonic orders of Section~\ref{sec:cert}, relative exponent $1.2/79\,526$, and the regulated kernel. Set
\[
 (y_1,y_2,y_3,y_4)=((0,0),(4,0),(1,2),(5,4)).
\]
Each patch has sites at $x_i\pm(1,0)$, strength $h=0.5$ at each site, and internal phases $(-\delta/2,+\delta/2)$. For spacing $\ell=2$, the local coefficients in~\eqref{eq:b} take the form
\begin{equation}\label{eq:two}
 b_i(m)=\sum_{n\in\Z} I_n(h)I_{m-n}(h)
 \exp\!\left(\eta q_i^2 n(m-n)f(\ell)-\iu(m-2n)\delta/2\right).
\end{equation}
A division by $I_0(h)^2$ in both $b_i(m)$ and $b_i(0)$ leaves their ratio unchanged. At zero common offsets~\eqref{eq:full} predicts the coefficient $2H_y(q)\Rea\prod_i b_i(1)/b_i(0)$, where the real part is taken after multiplying the ratios.

For the finite sums impose $|n_{iu}|\le5$ and retain every assignment satisfying $\sum_{i,u}q_i n_{iu}=0$. Evaluating all 15 nonempty subsets gives the four-object cluster by~\eqref{eq:mob}. There are $118\,613$ neutral assignments for the full eight-site calculation at cutoff 5 and $321\,167$ at cutoff 6. Six pair terms are also evaluated in their internally neutral sectors, using cutoff 7 and $\exp(z)-1$ and $\log(1+z)$ in cancellation-resistant arithmetic. Every charged pair relation needs a net index of magnitude at least 22 at one of its patches. Those channels are outside these finite sums. They are bounded asymptotically by the integer certificate and Lemma~\ref{lem:sector}.

Figure~\ref{fig:finite} shows all sampled dilations; Table~\ref{tab:four} gives the large-$R$ fits and the independently evaluated amplitude.
\begin{figure}[htbp]
\centering
\plate{finite-patch-decay.pdf}{Both full clusters decay near power 0.6. The six neutral pairs decay near power 4 for uniform offsets and near power 2 for split offsets. Both panels use the same log scales.}
\caption{\textbf{Full and pair energies separate under dilation.} Points are deterministic truncated Fourier sums in the regulated two-film model at $R=8,16,\ldots,1024$; lines connect samples. The upper circles show the absolute full cluster (site cutoff $5$). The six finer traces and their shaded span show the internally neutral parts of the six pair energies (cutoff $7$), not an uncertainty band. Both panels have the same log scales. Splitting the two internal offsets changes the pair slopes, while the full slope remains close to $-0.6$. No proper charged sector or three-contact cluster is plotted separately.}
\label{fig:finite}
\end{figure}

\begin{table}[htbp]
\centering\small
\caption{Four-contact regulated Gaussian sums. Powers are the negatives of least-squares slopes of log magnitudes against $\log R$ at $R=128,256,512,1024$. The interval spans six different pairs. It is not a confidence interval. The coefficient is evaluated separately from the cluster sum using~\eqref{eq:two} with $-16\le n\le16$, not from the slope fit.}
\label{tab:four}
\begin{tabular}{@{}lcc@{}}
\toprule
 & $\delta=0$ & $\delta=0.7$ \\
\midrule
Fitted four-contact power & 0.599620604 & 0.599689217 \\
Fitted neutral pair powers (min to max) & 3.9999648--4.0000066 & 1.9999831--2.0000002 \\
Predicted leading coefficient & 0.0406365657 & 0.0331888121 \\
$R^{0.6}|U_{[4]}|/(\kb)$ at $R=1024$ & 0.0406236660 & 0.0331802059 \\
Ratio of observed to predicted & 0.99968256 & 0.99974069 \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

At $R=32$ the phase-even dimensionless full energy changes from $-0.00506617924$ at cutoff 3 to $-0.00506618117$ at cutoff 4. Cutoffs 5 and 6 give $-0.0050661811664120$ and $-0.0050661811664124$, respectively. A shift by $\pi$ on the last patch gives $+0.0050919650802749$ at cutoff 5. The unequal magnitudes are compatible with reversal only of the leading term.

\Needspace{4\baselineskip}
With one site per patch instead of two, the four-contact energies at cutoff 6 are $-4.20945\times10^{-4}$, $-1.83256\times10^{-4}$ and $-7.97710\times10^{-5}$ for $R=32,128,512$, respectively. With the fluctuating modes switched off and one factor per object, direct quadrature over the global phase at $131\,072$ points gives $1.0069179262999643$ after division by $I_0(h)^4$. Fourier summation at per-site cutoff 8 gives $1.0069179262999648$. At $R=8$ the independent neutral-pair formula and the subset logarithms agree within $5.4\times10^{-16}$ in absolute dimensionless energy at matched cutoff 6, for all six pairs and both offsets. These tests check normalization and subtraction in the finite calculations. They do not provide certified Fourier truncation errors. Many three-object subtractions reach a numerical floor of order $10^{-13}$ or smaller. No triple exponent is extracted from them. The bound for triples comes from~\eqref{eq:pr}.

A geometric exception is visible on replacing $y_3=(1,2)$ by $(1,3)$. For the pair $(2,3)$ the displacement then lies along a diagonal. For horizontal internal dipoles its mixed derivative is proportional to $\partial_1^2\log|r|=(r_2^2-r_1^2)/|r|^4$, which vanishes there. For centered two-site patches the next term in the double difference of the regulated kernel is $O(R^{-4})$ by symmetric Taylor expansion. The fitted powers for this neutral pair become $7.99999$ for $\delta=0$ and $4.00000$ for $\delta=0.7$. The theorem is an upper bound on magnitudes and permits such directional zeros.

For the ordinary three-edge cycle take the first three centers, the same two-site patches and $\eta_a=0.2$ on each independent film. The predicted triple power is $0.6$. Table~\ref{tab:cycle} reports deterministic fits for the regulated field and for a square torus. The lattice values use~\eqref{eq:torus} by discrete Fourier transform at $L=4096$ for the displayed fit. For comparison, at $R=64$ the triple energies $U_{123}/(\kb)$ are $-0.003275$, $-0.003173$ and $-0.003148$ on tori of side $1024$, $2048$ and $4096$, respectively. The all-site cutoff is 5. With uniform phases in the regulated model the triple energy at $R=40$ is $-0.0101473986002615$ at both cutoffs 5 and 7 to the shown precision. These are cutoff comparisons at one separation, not a uniform bound.
\begin{table}[htbp]
\centering\small
\caption{Fitted powers for the three-film simple cycle. Regulated fits use $R=320,640,1280,2560$. The lattice fit uses $R=16,32,64,128$ at $L=4096$. All three pair energies were evaluated separately before subtracting them from the total interaction.}
\label{tab:cycle}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Bulk and offsets & $U_{123}$ & $U_{12}$ & $U_{13}$ & $U_{23}$\\
\midrule
Regulated, $\delta=0$   & 0.59950 & 4.00000 & 4.00000 & 3.99999\\
Regulated, $\delta=0.7$ & 0.59957 & 2.00000 & 2.00000 & 2.00000\\
Lattice torus, $\delta=0$ & 0.59405 & 3.95516 & 4.02265 & 3.90785\\
\bottomrule
\end{tabular}
\end{table}

The triangle tests isolate the neutral dipole channel opened by an internal phase difference. The four-object test additionally distinguishes that channel from charged proper processes which exist even for points. In both geometries the proof controls the untruncated Gaussian model, while the numerical values describe the specified finite sums. The local lattice calculation tests three films and three contacts, not the four-object implementation. None of these calculations estimates an experimental force.

\FloatBarrier\clearpage
\appendix
\section{Integer enumeration for the four-contact certificate}\label{sec:listing}
For completeness, the following finite calculation specifies the exclusion in full. It uses Python integer operations. For a list $a$, the last coordinate of any solution is fixed by the preceding coordinates. The loop ranges contain each feasible preceding coordinate since $|a_j n_j|\le\sqrt{C}$. These two observations prove that the returned set is exhaustive.
\begin{small}
\begin{verbatim}
from itertools import product
from math import isqrt

def relations(a, C):
    B = [isqrt(C) // abs(x) for x in a[:-1]]
    result = set()
    for t in product(*(range(-b, b + 1) for b in B)):
        s = -sum(x*j for x, j in zip(a, t))
        if s % a[-1] == 0:
            n = t + (s // a[-1],)
            if 0 < sum((x*j)**2 for x, j in zip(a, n)) <= C:
                result.add(n)
    return result

q = (155, 126, -149, -132)
assert relations(q, 795260) == {(j,)*4 for j in (-3,-2,-1,1,2,3)}
for i in range(4):
    face = relations(q[:i] + q[i+1:], 1265832)
    assert face == ({(-5,-6,2),(5,6,-2)} if i == 0 else set())
\end{verbatim}
\end{small}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis, figures, and manuscript preparation. Gemini Neon High assisted with editorial review. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}\small
\bibitem{schaden} M. Schaden, Irreducible scalar many-body Casimir energies: theorems and numerical studies, \arx{1112.3274}.
\bibitem{hh} H. Hobrecht and A. Hucht, Many-body critical Casimir interactions in colloidal suspensions, \arx{1503.00254}.
\bibitem{squarcini} A. Squarcini, A. Macio\l ek, E. Eisenriegler and S. Dietrich, Critical Casimir interaction between colloidal Janus-type particles in two spatial dimensions, \arx{1908.06950}.
\bibitem{noruzifar} E. Noruzifar, J. Wagner and R. Zandi, Scattering approach for fluctuation-induced interactions at fluid interfaces, \arx{1306.4718}.
\bibitem{paladugu} S. Paladugu et al., Nonadditivity of critical Casimir forces, \href{https://doi.org/10.1038/ncomms11403}{Nature Communications \textbf{7}, 11403 (2016)}.
\bibitem{buchler} H. P. B\"uchler, A. Micheli and P. Zoller, Three-body interactions with cold polar molecules, \arx{cond-mat/0703688}.
\bibitem{delfino} G. Delfino and G. Mussardo, Non-integrable aspects of the multi-frequency sine-Gordon model, \arx{hep-th/9709028}.
\bibitem{zukovic} M. \v Zukovi\v c and G. Kalagov, XY model with higher-order exchange, \arx{1709.01715}.
\bibitem{feinberg} D. Feinberg et al., Quartets and the current-phase structure of a double quantum dot superconducting bijunction at equilibrium, \arx{1412.3944}.
\bibitem{melo} A. Melo, V. Fatemi and A. R. Akhmerov, Multiplet supercurrent in Josephson tunneling circuits, \arx{2104.11239}.
\bibitem{hermele} M. Hermele, G. Refael, M. P. A. Fisher and P. M. Goldbart, Fate of the Josephson effect in thin-film superconductors, \arx{cond-mat/0508301}.
\bibitem{levchenko} A. Levchenko, Casimir effect in Josephson junctions, \arx{2410.08398}.
\bibitem{rech} J. Rech et al., A proposal for the observation of nonlocal multipair production: the biSQUID, \arx{1404.4779}.
\bibitem{ohnmacht} D. C. Ohnmacht et al., Quartet tomography in multiterminal Josephson junctions, \arx{2311.18544}.
\bibitem{ohern} C. S. O'Hern, T. C. Lubensky and J. Toner, Sliding phases in XY-models, crystals, and cationic lipid-DNA complexes, \arx{cond-mat/9904415}.
\bibitem{sondhi} S. L. Sondhi and K. Yang, Sliding phases via magnetic fields, \arx{cond-mat/0007349}.
\bibitem{fs} J. Fr\"ohlich and T. Spencer, The Kosterlitz--Thouless transition in two-dimensional Abelian spin systems and the Coulomb gas, \href{https://doi.org/10.1007/BF01208273}{Communications in Mathematical Physics \textbf{81}, 527--602 (1981)}.
\end{thebibliography}
\end{document}